\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Local sources and minimal attractors in small bimatrix games},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathcal P}
\newcommand{\Attr}{\mathcal A}
\title{Local sources and minimal attractors\\ in small bimatrix games}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
For a sink equilibrium of a bimatrix game, consider the union of all product faces whose pure profiles belong to the sink. We prove that this set attracts a neighborhood uniformly under the replicator flow if and only if the sink has no local source, both in two-row games with arbitrary payoff ties and in strict three-by-three games.

With two rows, the test takes linearly many payoff comparisons once the sink is given. There are only finitely many attracting sets, and we describe every minimal attractor by specifying which regions its backward orbits must avoid. A five-column example shows that the resulting set can vary while the preference graph stays fixed. In strict three-by-three games, even attraction of the original union can vary. The decisive case has one missing cell. The signs of two payoff expressions decide attraction. We use Brouwer's plane translation theorem to rule out a backward orbit that would stay near the union without ever entering it.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}
Suppose a set of pure profiles is strongly connected by unilateral weak improvements and no such improvement leads out. Independent mixing assigns probability one to this set exactly when it contains the product of the players' supports. Does the resulting set of mixed profiles attract a neighborhood uniformly? If it fails to attract, which points must we add to obtain a minimal attractor?

The set of pure profiles is a \emph{sink equilibrium}, and the union of the corresponding faces is its \emph{content}. Biggar and Shames~\cite[Theorem~5.2]{BS} showed that the content lies in a single chain component of the replicator flow. Biggar and Papadimitriou~\cite[Sections~2--4]{BP} identified a local obstruction to attraction and asked about its converse and the completion of a sink. Their \emph{local source} is a stationary point in the content specified by payoff comparisons on a larger face. Some orbit outside the content then converges to the point in backward time.

We prove the converse in two classes of games. For two rows and any number of columns, Theorem~\ref{two:criterion} gives an ordinal test valid even with ties. For three rows and three columns with strict preferences, Theorem~\ref{sm:main} gives the same equivalence, but the answer can depend on payoff magnitudes. The distinction already occurs when just one cell is missing from the sink. The converse fails in larger games. In the strict four-by-four family of~\cite[Theorem~1.1]{YuanSunThreshold} the sink has no local source anywhere in the parameter range, yet its content is unstable above a heteroclinic threshold.

For general bimatrix games, pseudoconvexity suffices for attraction~\cite[Theorem~3.6]{BP}. Weighted payoff inequalities give tests for contraction, and nonpositive sums of the two gains across each missing corner give quantitative decay of the outside mass~\cite[Theorem~3.2 and Proposition~3.3]{YuanSunCertificates}. Here the test asks whether a stationary point with specified support and strict payoff gaps exists. In the absence of a local source, we must rule out every orbit outside the content whose entire past stays in a sufficiently small neighborhood of it.

With two rows we can also determine the smallest attracting set containing a given sink. In general, minimal attractors correspond to isolated sink chain components, and a game may have none~\cite[Corollary~2.4 and Theorem~4.1]{YuanSunMergers}. With two rows, stationary points separate nested attracting sets. This gives finiteness and reduces completion to the question of which saddles must be included. Theorem~\ref{two:full} gives a backward-orbit formula, and Proposition~\ref{two:five} shows why the rankings alone cannot determine the completion.

For strict three-by-three games, Section~\ref{sm:section} reduces the problem to a six-cycle and a game with one missing cell. In the latter game two signed determinants control the answer. When both vanish, a pair of integral estimates cancels the payoffs on the central two-by-two subgame. When one is negative, Section~\ref{gap} rescales the log ratios and extends the resulting return map to the plane. This step rules out recurrent switching without assuming eventual periodicity.

\subsection{Sink equilibria and local sources}

Let~$A,B\in\R^{I\times J}$ be the payoffs of the row and column players, with~$I,J$ finite and nonempty. On~$X=\Delta(I)\times\Delta(J)$ the replicator flow~$\varphi_t$ solves
\begin{equation}\label{rd}
 \dot x_i=x_i\big((Ay)_i-x^{\mathsf T}Ay\big),\qquad
 \dot y_j=y_j\big((B^{\mathsf T}x)_j-x^{\mathsf T}By\big)\,.
\end{equation}
A face is the product of the simplices on two nonempty action subsets. Each face and its relative interior are invariant under the flow in both time directions. We identify a pure profile~$(i,j)$ with~$(e_i,e_j)$. A stationary point is a zero of~\eqref{rd} and need not be a Nash equilibrium.

The \emph{preference graph} has a directed edge between pure profiles for each unilateral change that weakly improves the deviator's payoff. Ties give edges in both directions. A \emph{sink equilibrium} is a strongly connected component~$H$ with no outgoing edge. Its \emph{content} is
\begin{equation*}
 K=\cont(H)=\{(x,y):\supp x\times\supp y\subseteq H\}
   =\{Z=0\},\qquad Z(x,y)=\sum_{(i,j)\notin H}x_i y_j\,.
\end{equation*}
Thus~$K$ is the union of all faces spanned by vertices of~$H$.

We call a nonempty compact invariant set~$D$ \emph{attracting} if some neighborhood~$U$ of~$D$ satisfies
\begin{equation}\label{uniform}
 \lim_{t\to\infty}\sup_{z\in U}\dist(\varphi_t z,D)=0\,.
\end{equation}
An inclusion-minimal attracting set is a \emph{minimal attractor}. We allow~$D=X$. All neighborhoods are relative to the state space under consideration. Uniform attraction implies Lyapunov stability by continuity on bounded time intervals. Conversely, stability and pointwise attraction on a neighborhood imply~\eqref{uniform} on a smaller compact neighborhood by a finite covering argument.

Following~\cite[Definition~2.1]{BP}, a \emph{local source} of~$H$ is a point~$z\in K\cap Y$ that is a quasi-strict Nash equilibrium of~$(-A,-B)$ on some face~$Y\not\subseteq K$. In the original game, each player earns the same payoff on all actions in use and a strictly higher payoff on every unused action available in~$Y$. The point~$z$ can be mixed.

\subsection{Backward orbits and invariant faces}

Write~$\alpha(z)$ for the set of accumulation points of~$\varphi_{-t}z$ as~$t\to\infty$. We recall the backward test of~\cite[Lemma~2.1]{YuanSunMergers}.

\begin{lemma}\label{pre:back}
A nonempty compact invariant set~$D$ is attracting if and only if it has a compact neighborhood~$U$ with
\begin{equation}\label{back}
 \{z:\varphi_{-t}z\in U\text{ for all }t\ge0\}=D\,.
\end{equation}
If~$D$ is attracting and~$\alpha(z)$ meets~$D$, then~$z\in D$.
\end{lemma}
\begin{proof}
Apply~\eqref{uniform} to the points~$\varphi_{-t}z$ in a compact attracting neighborhood. A sequence of such times tending to infinity suffices. Conversely, suppose~\eqref{back} holds. If points arbitrarily close to~$D$ could leave the interior of~$U$, their first exit times would tend to infinity. A limit of the exit points would lie on the boundary of~$U$ with its entire past in~$U$, contrary to~\eqref{back}. Thus the forward orbits of some neighborhood stay in~$U$. If attraction there were nonuniform, a sequence of endpoints at times tending to infinity would converge along a subsequence to a point outside~$D$ with its entire past in~$U$. This again contradicts~\eqref{back}.
\end{proof}

\begin{lemma}[Local source obstruction, cf.~{\cite[Lemma~2.2]{BP}}]\label{pre:source}
If~$H$ has a local source, then~$K$ is Lyapunov unstable.
\end{lemma}
\begin{proof}
At a local source~$z$ in a face~$Y$, eliminate one active probability per player and extend the equations smoothly to the affine hull of~$Y$. Order the remaining active coordinates first. The forward linearization is block upper triangular. The lower diagonal block is diagonal with strictly positive entries, the growth rates of the unused actions. Every generalized eigenspace for an eigenvalue of nonpositive real part therefore projects to zero in the unused coordinates. The unstable subspace projects onto all of them.

By the unstable manifold theorem~\cite[Theorem~9.4]{Teschl}, the local strong unstable manifold is tangent to that subspace, even if there are center directions. Its projection is a submersion at~$z$. We can thus choose a nearby point on the manifold with all the unused probabilities positive and the active ones still positive. This point lies in the relative interior of~$Y$, hence outside~$K$. Its backward orbit tends to~$z$, so points arbitrarily close to~$K$ reach a fixed positive distance from it.
\end{proof}

We use a few consequences of~\eqref{back}. For an attracting set~$D$, choose a compact neighborhood~$U$ inside one satisfying~\eqref{back}. We can take~$U$ arbitrarily small. Uniform attraction gives
\begin{equation}\label{trap}
 \varphi_t U\subseteq\operatorname{int}U\qquad\text{for all sufficiently large }t\,.
\end{equation}
By~\eqref{back}, the maximal invariant subset of this~$U$ is~$D$. Conversely, for a nonempty compact~$U$ satisfying~\eqref{trap}, every accumulation point of~$\varphi_{t_j}z_j$ with~$z_j\in U$ and~$t_j\to\infty$ has its entire orbit in~$U$. Hence the maximal invariant subset is nonempty, attracts~$U$ uniformly and lies in its interior.

Nonempty finite intersections of attracting sets are attracting, by intersecting the corresponding neighborhoods. The same argument applies on restricting to an invariant face that meets the set. If the restriction is proper, choose a proper trapping neighborhood~$U$ in the face. The complement of its relative interior in the face satisfies~\eqref{trap} for the reversed flow. It therefore contains a nonempty attracting set for that flow disjoint from the original one.

\begin{lemma}[Vertices and faces, {\cite[Lemma~2.2]{YuanSunMergers}}]\label{pre:face}
Every attracting set contains the content of some sink equilibrium. If it contains one vertex of~$H$, it contains~$K$. In particular, if~$K$ is attracting, it is a minimal attractor.
\end{lemma}
\begin{proof}
On the relative interior of any face, use coordinates~$\log(x_i/x_{i_0})$ and~$\log(y_j/y_{j_0})$ relative to one action per player. Each derivative is a payoff difference independent of that player's own coordinates. The divergence vanishes, so the flow preserves Lebesgue volume in these coordinates~\cite[Section~4]{Hofbauer}. In positive dimension no compact attracting set can lie entirely in this open face. A compact trapping neighborhood there would have finite volume, whereas its image in~\eqref{trap} would miss a nonempty open part of it.

Choose a face of least dimension meeting the attracting set. The preceding argument gives a vertex. At a strict improvement, the open edge has the initial vertex as its backward limit, so Lemma~\ref{pre:back} gives the whole edge whenever the initial vertex belongs to the set. Along a tie every point is stationary. The intersection of an attracting set with the stationary set is relatively open and closed, since every stationary point in the attracting neighborhood belongs to the set. Thus weak improvements also preserve membership. Following paths in the finite graph gives a sink equilibrium and all its vertices.

Induct on the dimension of a face whose vertices belong to the set. Once its boundary is included, any omission would yield a compact attracting set for the reversed flow in the relative interior, again contradicting volume preservation. Finally, any attracting subset of~$K$ must contain a vertex of~$H$ and hence all of~$K$.
\end{proof}

\section{Attraction in two-row games}\label{two:section}

Let~$I=\{1,2\}$ and~$|J|=n$. We allow all payoff ties. With~$p=x_1$ write
\begin{equation*}
 d_j=A_{1j}-A_{2j},\qquad c_j(p)=pB_{1j}+(1-p)B_{2j},\qquad D(y)=\sum_j d_jy_j\,.
\end{equation*}
Then~$\dot p=p(1-p)D(y)$ and~$\dot y_j=y_j(c_j(p)-\sum_k y_k c_k(p))$. Wherever the ratios are defined and positive,
\begin{equation*}\tag{T1}\label{T1}
 \frac{d}{dt}\log\frac p{1-p}=D(y),\qquad
 \frac{d}{dt}\log\frac{y_j}{y_k}=c_j(p)-c_k(p)\,.
\end{equation*}
For~$U\subseteq J$ put~$y_U=\sum_{j\in U}y_j$.

\subsection{A linear comparison test}

Partition the columns according to which rows of~$H$ they meet. Write~$L$ for those meeting only row~$1$, $R$ for those meeting only row~$2$, $M$ for those meeting both and~$E$ for those meeting neither. Since no weak improvement leaves~$H$,
\begin{equation*}\tag{T2}\label{T2}
 \begin{gathered}
 d_\ell>0\quad(\ell\in L),\qquad d_r<0\quad(r\in R)\,,\\
 c_i(1)>c_j(1)\qquad(i\in L\cup M,\ j\in R\cup E)\,,\\
 c_i(0)>c_j(0)\qquad(i\in R\cup M,\ j\in L\cup E)\,.
 \end{gathered}
\end{equation*}
In these coordinates~$Z=\Phi$, where
\begin{equation*}
 \Phi(p,y)=(1-p)y_L+py_R+y_E\,.
\end{equation*}
The graph joins any two vertices in the same row in at least one direction. Distinct sinks therefore occupy disjoint rows. A sink meeting both rows is unique and has~$M\ne\varnothing$, since some edge of a path within it changes rows.

\begin{theorem}\label{two:criterion}
For a two-row game the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item The content~$K$ is a minimal attractor.
\item The sink~$H$ has no local source.
\item All applicable comparisons in~\eqref{T3} hold.
\end{enumerate}
\smallskip
\begin{equation*}\tag{T3}\label{T3}
\begin{array}{c|c|c}
 \text{columns}&\text{condition}&\text{required comparison}\\ \hline
 \ell\in L,\ m\in M& d_m<0 & c_m(1)>c_\ell(1)\\
                   & d_m=0 & c_m(1)\ge c_\ell(1)\\ \hline
 r\in R,\ m\in M& d_m>0 & c_m(0)>c_r(0)\\
                 & d_m=0 & c_m(0)\ge c_r(0)
\end{array}
\end{equation*}
Given~$H$, the test uses~$O(n)$ payoff comparisons. In particular, the content of every one-row sink is a minimal attractor.
\end{theorem}

\begin{proof}
Each line of~\eqref{T3} compares a minimum with a maximum over two groups, so a single pass suffices. Empty groups impose no condition. A one-row sink has~$M=\varnothing$.

\emph{Failure of a comparison.} Consider the first two lines, since exchanging the rows gives the other two. In the subgame on~$m,\ell$, put~$q=y_\ell$. The equations are
\begin{equation*}\tag{T4}\label{T4}
 \dot p=p(1-p)\big((1-q)d_m+qd_\ell\big),\qquad
 \dot q=q(1-q)\big(c_\ell(p)-c_m(p)\big)\,.
\end{equation*}
When~$d_m<0$ and~$c_\ell(1)>c_m(1)$, the corner~$(p,q)=(1,0)$ is a local source. When~$d_m<0$ and~$c_\ell(1)=c_m(1)$, take~$p=1$ and~$q>0$ small enough that~$(1-q)d_m+qd_\ell<0$. Both columns are now active and tied. Finally, when~$d_m=0$ and~$c_\ell(1)>c_m(1)$, take~$q=0$ and~$p<1$ close enough to~$1$ that~$c_\ell(p)>c_m(p)$. Both rows are active and tied. Each point is in~$K$ and is a local source in a face containing the missing cell~$(2,\ell)$. Lemma~\ref{pre:source} applies.

\emph{Excluding backward orbits.} Assume~\eqref{T3}. Fix~$0<\eta<1/8$ so that the strict column inequalities in~\eqref{T2} hold uniformly on~$p\ge1-\eta$ and~$p\le\eta$, respectively. Require also that~$D(y)$ be uniformly positive for~$y_L\ge1-\eta$ and uniformly negative for~$y_R\ge1-\eta$. Choose~$0<\rho<\eta/2$. Suppose an orbit stays in~$0<\Phi\le\rho$ for all~$t\le0$. We first claim that
\begin{equation*}\tag{T5}\label{T5}
 y_M(t)\not\longrightarrow0\qquad(t\to-\infty)\,.
\end{equation*}
Otherwise~$\Phi\ge\min(p,1-p)(1-y_M)$ and continuity confine~$p$ to one endpoint interval for all sufficiently negative times. Suppose~$p\ge1-\eta$. Then~$y_L$ is bounded below by a positive constant, since~$p(y_R+y_E)\le\rho$. Any active column of~$R\cup E$ would force all~$L$ columns to vanish in backward time by~\eqref{T1}. In its absence~$y_L\to1$, and~$\Phi>0$ requires~$p<1$. The positive lower bound on~$D(y)$ forces~$p\to0$, also impossible. The other endpoint is symmetric.

Each~$M$ column strictly outperforms every~$E$ column at both endpoints and hence throughout~$[0,1]$. By~\eqref{T1} and~\eqref{T5}, $y_E=0$. At least one of~$L,R$ must be active. If~$\ell\in L$ is active, any~$m\in M$ with~$d_m<0$ strictly outperforms~$\ell$ at both endpoints by~\eqref{T2} and~\eqref{T3}. Thus~$y_m\to0$ in backward time. An active~$r\in R$ likewise eliminates the~$M$ columns with~$d_m>0$.

If both groups are active, take such~$\ell,r$. For each~$m\in M$ with~$d_m=0$ there are~$a,b>0$ with
\begin{equation*}
 c_m(p)-c_\ell(p)\ge a(1-p),\qquad c_m(p)-c_r(p)\ge bp\,.
\end{equation*}
At least one of~$p$ and~$1-p$ has infinite integral on the negative half-line. Thus~\eqref{T1} eliminates these columns too, contradicting~\eqref{T5}.

It remains, up to symmetry, to consider support in~$L\cup M$ with some~$\ell\in L$ active. When~$d_m=0$ we have~$c_m\ge c_\ell$ everywhere, whence
\begin{equation*}
 y_m(t)\le\frac{y_m(0)}{y_\ell(0)}y_\ell(t)\qquad(t\le0)\,.
\end{equation*}
The total mass on negative~$d_j$ tends to zero. The displayed bound controls the mass on zero~$d_j$ by a constant times the mass on positive~$d_j$. Hence the latter mass, and then~$D(y)$, have positive lower bounds sufficiently far in the past. Since~$p=1$ is excluded by~$\Phi>0$, we get~$p\to0$, including the case~$p\equiv0$. Near~$0$ all~$M$ columns strictly outperform~$\ell$, contradicting~\eqref{T5} once more. Lemmas~\ref{pre:back} and~\ref{pre:face} now give the conclusion.
\end{proof}

\subsection{Stationary points separate nested attracting sets}

The two-row equations also control what an attracting set can contain beyond the faces of a sink. The key is that an orbit confined to a compact subset of an open face is stationary or moves in a plane.

\begin{lemma}\label{two:separator}
If~$A_0\subsetneq B_0$ are attracting sets in a two-row game, then~$B_0\setminus A_0$ contains a stationary point.
\end{lemma}
\begin{proof}
Choose a face~$F$ of least dimension meeting the difference and a point~$z$ in the intersection. By Lemma~\ref{pre:back}, the nonempty compact invariant set~$\alpha(z)$ lies in~$B_0\setminus A_0$. By minimality it lies in the relative interior of~$F$.

Along an orbit in~$\alpha(z)$ all active probabilities are bounded away from zero. If the row is fixed, the column log ratios have constant derivatives, which must vanish by boundedness. Otherwise write~$U$ for the active columns, fix~$j_0\in U$ and put
\begin{equation*}
 w=\log\frac p{1-p},\qquad z_j=\log\frac{y_j}{y_{j_0}}\quad(j\in U\setminus\{j_0\})\,.
\end{equation*}
The vector of log ratios~$\mathbf z$ satisfies~$\dot{\mathbf z}=\mathbf a+\mathbf b p$ with constant vectors. A subsequential limit~$p_*$ of time averages of~$p$ belongs to~$(0,1)$ and satisfies~$\mathbf a+\mathbf b p_*=0$ by boundedness of~$\mathbf z$. If~$\mathbf b=0$, then~$y$ is constant, so boundedness of~$w$ forces stationarity. Otherwise~$\mathbf z=\mathbf z(0)+\mathbf b s$ defines an invariant plane with equations
\begin{equation*}\tag{T6}\label{T6}
 \dot w=D\big(y(\mathbf z(0)+\mathbf b s)\big),\qquad
 \dot s=\frac{e^w}{1+e^w}-p_*\,.
\end{equation*}
Here~$y(\cdot)$ inverts the log-ratio coordinates on the face. The planar orbit is bounded. If its forward limit set contains no stationary point, the Poincar\'e--Bendixson theorem~\cite[Lemma~7.13]{Teschl} gives a periodic orbit in~$\alpha(z)$.

This orbit bounds an invariant closed disk~$P$ of finite area. Equation~\eqref{T6} has zero divergence. Any attracting set meeting~$P$ contains it. Indeed, take its trapping neighborhood~$U_0$ and restrict~\eqref{trap} to~$P$. The compact image of~$U_0\cap P$ lies in its relative interior and has the same area. If the image were proper in~$P$, it would have a relative boundary point by connectedness. Near this point the difference would contain a nonempty relatively open subset of~$P$, of positive area. Thus~$P\subseteq U_0$ and invariance gives the claim.

Applying this to~$B_0$ and~$A_0$ yields~$P\subseteq B_0\setminus A_0$. For every positive integer~$n$ the time-$1/n$ map on~$P$ has a fixed point by Brouwer's fixed point theorem. Any accumulation point of these fixed points as~$n\to\infty$ is stationary, since the difference quotients converge uniformly on~$P$ to the vector field.
\end{proof}

\begin{corollary}\label{two:finite}
Every two-row game has only finitely many attracting sets.
\end{corollary}
\begin{proof}
For each fixed pair of supports the stationary points form a convex set. The equal-payoff conditions on active actions are linear in the opponent's probabilities. There are finitely many such sets and an attracting set contains either all or none of each, by relative openness and closedness on stationary points. Two attracting sets containing the same stationary points have nonempty intersection by Lemma~\ref{pre:face}. Applying Lemma~\ref{two:separator} to the intersection and each original set shows that they coincide.
\end{proof}

\section{Completing a two-row sink}\label{completion}

Suppose~$H$ meets both rows. Every attracting set then contains~$K$, since~$H$ is unique. To find the smallest one, compare the two kinds of columns meeting just one row with the lower envelope of the columns meeting both,
\begin{equation*}
 G(p)=\min_{m\in M}c_m(p)\,.
\end{equation*}
For~$(\ell,r)\in L\times R$, the lines~$c_\ell,c_r$ cross at a unique~$p_{\ell r}\in(0,1)$ by~\eqref{T2}. Put
\begin{equation*}
 h_{\ell r}=c_\ell(p_{\ell r})=c_r(p_{\ell r}),\qquad
 \PP=\{(\ell,r)\in L\times R:h_{\ell r}<G(p_{\ell r})\}\,.
\end{equation*}
Choose~$\eta$ as in the proof of Theorem~\ref{two:criterion}. Such an~$\eta$ exists by~\eqref{T2} and continuity, independently of whether~\eqref{T3} holds. Define the open set
\begin{equation*}\tag{T7}\label{T7}
 \begin{aligned}
 O={}&\{y_E>0\}\ \cup\!
 \bigcup_{(\ell,r)\in\PP}\{y_\ell>0,\ y_r>0\}\\
 &{}\cup\{p>1-\eta,\ y_R>1-\eta\}
 \ \cup\ \{p<\eta,\ y_L>1-\eta\}\,.
 \end{aligned}
\end{equation*}

\begin{theorem}\label{two:full}
If~$H$ meets both rows, the unique minimal attractor is
\begin{equation*}\tag{T8}\label{T8}
 \Attr=X\setminus\bigcup_{t\ge0}\varphi_t(O)
      =\{z:\varphi_{-t}z\notin O\text{ for all }t\ge0\}\,.
\end{equation*}
It is independent of the admissible choice of~$\eta$. If no sink meets both rows, the minimal attractors are precisely the contents of the one-row sinks.
\end{theorem}

We first show that the set in~\eqref{T8} attracts. To prove minimality it will then suffice to account for its stationary points. The distinction between a crossing below the envelope and one on or above it enters both steps.

\subsection{Backward returns to the excluded set}

\begin{lemma}\label{two:trap}
The set~$V=\bigcup_{t\ge0}\varphi_t(O)$ is invariant in both time directions, and~$X\setminus V$ is an attracting set containing~$K$.
\end{lemma}
\begin{proof}
Since~$K$ is invariant and disjoint from~$O$, it misses~$V$. The result is immediate for~$O=\varnothing$. Otherwise fix~$0<\delta<\eta/(4(n+1))$ and let~$Q\subset O$ be the union of the closed sets
\begin{equation*}
 \begin{gathered}
 \{y_E\ge\delta\},\qquad
 \{y_\ell\ge\delta,\ y_r\ge\delta\}\quad((\ell,r)\in\PP)\,,\\
 \{p\ge1-\eta/2,\ y_R\ge1-\eta/2\},\qquad
 \{p\le\eta/2,\ y_L\ge1-\eta/2\}\,.
 \end{gathered}
\end{equation*}
We claim that~$\alpha(z)$ meets~$\operatorname{int}Q$ for every~$z\in O$.

Consider first a point of the endpoint region near~$p=1$ with~$y_E=0$. In backward time both~$p$ and~$y_R$ are nondecreasing and tend to~$1$. Indeed~$D(y)$ is uniformly negative there, and all~$R$ columns earn uniformly less than the~$L\cup M$ columns. The endpoint near~$0$ is symmetric.

\emph{Supports containing an excluded column or pair.} In the remaining cases the active column set~$U$ contains a column of~$E$ or a pair in~$\PP$. For some~$\kappa>0$ we have
\begin{equation*}\tag{T9}\label{T9}
 \min_{j\in U} c_j(p)\le G(p)-\kappa\qquad(0\le p\le1)\,.
\end{equation*}
For~$E$ this follows from strict comparisons at both endpoints. For a pair~$(\ell,r)\in\PP$, the concave function~$G-c_\ell$ is positive at both ends of~$[0,p_{\ell r}]$, and~$G-c_r$ is positive at both ends of~$[p_{\ell r},1]$.

Put~$\bar p_t=t^{-1}\int_{-t}^0 p(s)\,ds$. Since the~$c_j$ are affine, integration of~\eqref{T1} gives
\begin{equation*}\tag{T10}\label{T10}
 y_j(-t)=\frac{y_j(0)\exp(-t c_j(\bar p_t))}
 {\sum_{k\in U}y_k(0)\exp(-t c_k(\bar p_t))}\,.
\end{equation*}
Consequently~$y_M(-t)$ decays exponentially by~\eqref{T9}. For each point of~$\alpha(z)$ take a subsequence approaching it along which~$\bar p_t\to b$. Each column active at that point minimizes~$c_j(b)$ over~$U$. If~$\ell'\in L$ and~$r'\in R$ are both active there, then~$b=p_{\ell'r'}$ and~\eqref{T9} gives~$(\ell',r')\in\PP$.

\emph{Exclusion of the opposite endpoints.} Suppose that along times~$s_i\to-\infty$ both~$p(s_i)$ and~$y_L(s_i)$ tend to~$1$. We have~$y_L>0$ and also~$y_R+y_E>0$ by the support assumption. Choose~$T>0$ with~$y_M(t)<\eta/4$ for~$t\le-T$. While~$p\ge1-\eta$, the ratio~$\xi=(y_R+y_E)/y_L$ decreases in forward time by~\eqref{T2} and the choice of~$\eta$. Start at~$s_i<-T$ with~$p>1-\eta$ and~$\xi<\eta/4$. As long as these bounds hold, $y_L=(1-y_M)/(1+\xi)>1-\eta$, so~$p$ is nondecreasing. The bounds persist up to~$-T$. This gives~$0<\xi(-T)\le\xi(s_i)\to0$, a contradiction. By symmetry~$\alpha(z)$ also misses~$\{p=0,\ y_R=1\}$.

\emph{Entry into the interior.} If~$\alpha(z)$ misses~$\operatorname{int}Q$, then throughout~$\alpha(z)$ we have~$y_M=0$, $y_E\le\delta$ and no~$\ell\in L,r\in R$ with both masses greater than~$\delta$. Any such pair would belong to~$\PP$. Hence at every point either~$y_L\ge1-(n+1)\delta$ or~$y_R\ge1-(n+1)\delta$. These closed alternatives are disjoint. Since~$\alpha(z)$ is connected, one holds throughout it.

Suppose the first holds. If~$p<1$ somewhere, the backward orbit of that point stays in~$\alpha(z)$, where~$D(y)$ is uniformly positive, so~$p\to0$. It must enter~$\operatorname{int}Q$. If~$p=1$ everywhere, any active~$R\cup E$ column would force~$y_L\to0$ in backward time. Thus~$y_L=1$ throughout, which was just excluded. The second alternative follows by exchanging the rows. This proves the claim.

\emph{Uniform trapping.} Every point of~$V$ now visits~$\operatorname{int}Q$ at arbitrarily late backward times. Its entire past lies in~$V$, by forward invariance. By continuity and a finite subcover, every point of~$Q$ has a backward return to~$\operatorname{int}Q$ at some time in a common interval~$[1,T_0]$. Iterating, we get
\begin{equation*}
 \varphi_{-t}Q\subseteq Q'=\bigcup_{0\le s\le T_0}\varphi_{-s}Q\subset V
 \qquad(t\ge0)\,.
\end{equation*}
Choose a compact~$N$ with~$Q'\subset\operatorname{int}N\subseteq N\subset V$. A second finite subcover gives a uniform upper bound on the time to reach~$\operatorname{int}Q$ from~$N$ in backward time. From then on the orbit stays in~$Q'$. Thus~$\varphi_{-t}N\subseteq\operatorname{int}N$ for all large~$t$. The complement of~$\operatorname{int}N$ satisfies~\eqref{trap} in forward time. Its maximal invariant subset is exactly~$X\setminus V$, since every point of~$V$ visits~$Q$ in backward time.
\end{proof}

\subsection{Which saddles must be included?}

\begin{lemma}\label{two:bridge}
Let~$\ell\in L$ and~$r\in R$. If~$h_{\ell r}\ge G(p_{\ell r})$, every attracting set containing~$K$ contains the interior saddle of the subgame on~$\ell,r$.
\end{lemma}
\begin{proof}
Fix such an attracting set~$D_0$. Write~$p_*=p_{\ell r}$, $h=h_{\ell r}$ and~$q_*=-d_r/(d_\ell-d_r)$. The saddle in question is
\begin{equation*}
 s_*=\big(p_*,q_*e_\ell+(1-q_*)e_r\big)\,.
\end{equation*}

We use a property of two columns~$i,j$ with~$d_i>0>d_j$ and~$c_i-c_j$ negative at~$0$ and positive at~$1$. In coordinates~$p,q=y_i$ their equations have the form
\begin{equation*}\tag{T11}\label{T11}
 \dot p=a p(1-p)(q-\widehat q),\qquad
 \dot q=b q(1-q)(p-\widehat p),\qquad a,b>0\,,
\end{equation*}
where~$0<\widehat p,\widehat q<1$. The linearization has two eigenvalues of opposite sign. The two stable branches lie in~$p>\widehat p,q<\widehat q$ and~$p<\widehat p,q>\widehat q$. In backward time both coordinates move monotonically away from the saddle, to the pure profiles~$(1,j)$ and~$(2,i)$, respectively. Likewise the unstable branches lead to~$(1,i)$ and~$(2,j)$. If either incoming vertex is in~$D_0$, Lemma~\ref{pre:back} and closedness put the saddle in~$D_0$.

Choose~$m\in M$ attaining~$G(p_*)$. We distinguish equality from strict inequality.

\emph{A crossing on the envelope.} Suppose~$h=c_m(p_*)$. If~$d_m=0$, the point~$(p_*,e_m)$ is stationary and belongs to~$K$. If~$d_m<0$, the columns~$\ell,m$ meet at~$p_*$. By~\eqref{T2} and affinity, they satisfy the hypotheses of~\eqref{T11}. Their saddle belongs to~$D_0$ because~$(1,m)\in H$. For~$d_m>0$ use~$m,r$ and~$(2,m)\in H$. In all three cases the stationary point obtained joins~$s_*$ by a segment of stationary points. Along the segment~$p=p_*$, the active columns are tied and~$D(y)=0$. Relative openness and closedness on stationary points give~$s_*\in D_0$.

\emph{A crossing above the envelope.} Suppose~$h>c_m(p_*)$. If~$d_m=0$, take~$p=p_*$ and split the mass off~$m$ between~$\ell,r$ in the ratio~$q_*:(1-q_*)$. The equations preserve both constraints. With all three columns active the orbit runs from~$(p_*,e_m)$ to~$s_*$, as required.

Suppose~$d_m<0$. The other sign follows by exchanging the rows and interchanging~$\ell,r$. By~\eqref{T2} and the strict gap at~$p_*$,
\begin{equation*}
 c_\ell(1)>c_m(1)>c_r(1),\qquad c_\ell(0)<c_m(0)<c_r(0)\,.
\end{equation*}
The columns~$\ell,m$ cross at some~$p_1<p_*$, and their saddle~$s_1$ belongs to~$D_0$ by~\eqref{T11}. At~$s_1$ the unused column~$r$ has growth rate~$c_r(p_1)-c_\ell(p_1)>0$. In the three-dimensional subgame on~$\ell,m,r$, the saddle~$s_1$ is hyperbolic with two positive eigenvalues. Its local unstable manifold is transverse to~$y_r=0$ and meets this face in the unstable curve of the two-column system. Take a small disk on the manifold cut by this curve into two halves. The open half with~$y_r>0$ is connected, lies in the interior of the subgame and belongs to~$D_0$ by Lemma~\ref{pre:back}.

The two branches in~$y_r=0$ tend to~$(1,\ell)$ and~$(2,m)$. The first is a strict pure Nash equilibrium of the three-column subgame, so some points in the open half-disk converge to it. Near~$(2,m)$ choose a region where both~$p$ and~$y_\ell$ are small. Throughout this region~$D(y)$ is uniformly negative and~$c_r>c_m>c_\ell$ with uniform gaps. It is forward invariant and every point there with~$y_r>0$ converges to~$(2,r)$. Continuous dependence up to a finite entry time gives points of the open half-disk in this second basin as well. These two basins are disjoint and open. Connectedness gives an orbit in the open half-disk converging to neither vertex.

For this orbit, $y_m$ decays exponentially. Indeed, $\max(c_\ell,c_r)-c_m$ is bounded below by a positive constant on~$[0,1]$, by checking the endpoints and~$p_*$ on its two affine pieces. Apply the forward version of~\eqref{T10}. The forward limit set lies on~$y_m=0$. To identify it, put~$U(p,y)=(p-p_*)(y_\ell-q_*)$. On that face~\eqref{T11} gives
\begin{equation*}
 \dot U=a p(1-p)(y_\ell-q_*)^2+b y_\ell(1-y_\ell)(p-p_*)^2\,.
\end{equation*}
Off the face the error in this formula is uniformly~$O(y_m)$ by smoothness. Thus the negative part of~$\dot U$ is integrable and~$U$ is bounded, so~$U$ has a limit. It is constant on the forward limit set. By invariance the displayed derivative vanishes there, leaving only the four corners and~$s_*$. Connectedness selects a single point. Neither incoming corner can be the limit of this interior orbit, since an active action would enjoy a uniformly positive payoff advantage near the corner, contradicting~\eqref{T1}. We avoided the basins of the other two corners. Hence the orbit tends to~$s_*$, which belongs to~$D_0$ by closedness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two:full}]
When all sinks occupy a single row each, the assertion follows from Theorem~\ref{two:criterion} and Lemma~\ref{pre:face}. Otherwise Lemma~\ref{two:trap} makes~$\Attr$ attracting. Every attracting set~$D_0$ contains~$K$. We show that it contains all stationary points of~$\Attr$.

At~$p=0$ or~$1$, the active columns of a stationary point are tied. By~\eqref{T2} their cells in that row are either all in~$H$ or all outside. The latter case is excluded by~\eqref{T7}. At~$0<p<1$ let~$U$ be the active columns. We have~$U\cap E=\varnothing$. All columns of~$U$ are tied at~$p$, so the convex set
\begin{equation*}
 \{(p,y):y\in\Delta(U),\ D(y)=0\}
\end{equation*}
consists of stationary points. It suffices that one belong to~$D_0$.

If some~$m\in U\cap M$ has~$d_m=0$, take~$y=e_m$. If two columns of~$U\cap M$ have opposite signs, mix just those two to achieve~$D(y)=0$. In each case the chosen support is contained in~$U\cap M$, so the point belongs to~$K$. If~$U\cap M$ is nonempty and all its~$d_m$ are negative, there must be some~$\ell\in U\cap L$. For any~$m\in U\cap M$, the columns~$\ell,m$ cross at~$p$ and satisfy~\eqref{T11} by~\eqref{T2}. The saddle belongs to~$D_0$ via~$(1,m)\in H$. Positive signs are symmetric. Finally, if~$U\cap M=\varnothing$, there must be~$\ell\in U\cap L$ and~$r\in U\cap R$. This pair lies outside~$\PP$ by~\eqref{T7}, so Lemma~\ref{two:bridge} supplies the saddle.

The attracting set~$\Attr\cap D_0$ contains every stationary point of~$\Attr$. Lemma~\ref{two:separator} gives~$\Attr\cap D_0=\Attr$. This proves minimality, uniqueness and independence of~$\eta$.
\end{proof}

\subsection{A fixed graph with different completions}\label{two:example}

\begin{proposition}\label{two:five}
There is a family of strict~$2\times5$ games indexed by~$v>1$ with a fixed preference graph and a unique sink~$H$ whose content never attracts. A fixed saddle outside~$K$ belongs to the minimal attractor exactly for~$v\ge2$.
\end{proposition}
\begin{proof}
Order the columns as~$\ell,r,m_1,m_2,m_3$. For~$v>1$ take the original payoffs
\begin{equation*}
 A=\begin{pmatrix}1&-1&-1&1&-1\\0&0&0&0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}v&0&v+1&1/2&1\\0&v&1/2&v+1&1\end{pmatrix}\,.
\end{equation*}
All unilateral rankings are strict and independent of~$v$. All cells except~$(2,\ell)$ and~$(1,r)$ form a sink. Indeed, there is an improvement cycle
\begin{equation*}
 (1,m_2)\to(1,\ell)\to(1,m_1)\to(2,m_1)\to(2,r)\to(2,m_2)\to(1,m_2)\,.
\end{equation*}
Insert~$(1,m_3)$ before~$(1,\ell)$ and~$(2,m_3)$ before~$(2,r)$. Neither excluded cell is reachable from these eight vertices. Since~$d_{m_3}<0$ and~$c_\ell(1)>c_{m_3}(1)$, the test~\eqref{T3} fails.

The subgame on~$\ell,r$ has the saddle~$s_*=(1/2,(1/2,1/2,0,0,0))$. Here
\begin{equation*}
 p_{\ell r}=\tfrac12,\quad h_{\ell r}=\tfrac v2,\quad
 G(1/2)=\min(1,v/2+3/4)=1\,.
\end{equation*}
For~$1<v<2$ the pair lies in~$\PP$, so~$s_*\in O$. For~$v\ge2$ both~$\PP$ and~$E$ are empty and the saddle misses both endpoint regions. Since it is stationary, \eqref{T8} gives~$s_*\in\Attr$ exactly for~$v\ge2$.
\end{proof}

\section{Strict three-by-three games}\label{sm:section}

A game is \emph{strict} here if, against each pure action of the opponent, a player's pure actions have pairwise distinct payoffs. This places no nondegeneracy condition on mixed stationary points.

\begin{theorem}\label{sm:main}
In a strict~$3\times3$ game, the content~$K$ is a minimal attractor if and only if~$H$ has no local source. For rational payoffs this property can be decided by finitely many rational linear programs.
\end{theorem}

For the linear programs, enumerate actual supports whose rectangle is in~$H$ and enlarged supports whose rectangle meets the complement. Require probability normalization and equal payoffs within each actual support. Maximize a common lower bound on active probabilities and on the payoff gains of all unused actions in the enlarged subgame. These are linear constraints because the game is bimatrix. A positive feasible margin in any program detects a local source. Corollary~\ref{sm:criterion} below gives a direct sign test.

By Lemmas~\ref{pre:back}--\ref{pre:face}, it remains to exclude orbits staying in~$0<Z\le\epsilon$ for all backward time when~$\epsilon>0$ is sufficiently small and no local source exists. A pure local source occurs precisely when some~$(k,l)\in H$ and~$(i,j)\notin H$ satisfy
\begin{equation*}\tag{S1}\label{S1}
 A_{il}>A_{kl},\qquad B_{kj}>B_{kl}\,.
\end{equation*}
Indeed these inequalities give the source in the indicated two-by-two face. Conversely, any missing cell in a witnessing face for a pure source differs from it in both coordinates by terminality. The first reductions use only the absence of~\eqref{S1}.

\subsection{Reduction to two ordinal patterns}

\paragraph{Small supports.}
Restrict to the rectangle of active actions. If it has at most two rows, intersect~$H$ with this rectangle. The intersection is nonempty for~$Z<1$ and has no outgoing weak improvement in the rectangle. It need not be strongly connected. In one row, any active outside column earns strictly less than every inside column, so in backward time the outside mass tends to~$1$. In two rows~\eqref{T2} holds on the rectangle, and failure of~\eqref{T3} would give~\eqref{S1} because there are no ties. The exclusion argument from~\eqref{T5} onward uses only these comparisons. It rules out the proposed orbit. Interchanging the players handles at most two columns.

This argument still applies when the log-ratio derivatives have additive errors tending to zero in backward time. Indeed, strictness eliminates the cases~$d_m=0$. All remaining estimates use finitely many uniform strict gaps, which retain at least half their size sufficiently far in the past. We may choose the neighborhood size uniformly over the finitely many rectangles.

\paragraph{Eliminating a strictly better action.}
We can thus assume full support. If some row misses~$H$, its backward logarithmic growth rate is uniformly positive on~$K$. At each point of~$K$, every active row strictly outperforms that row against every active column by terminality. Compactness extends the bound to~$Z\le\epsilon$ for small~$\epsilon$, which is impossible for a positive bounded probability over infinite backward time. Thus~$H$ meets all rows and likewise all columns.

Suppose one row strictly outperforms another fixed row against every column. The better row vanishes exponentially in backward time by the log-ratio equation. Delete it and renormalize the other two. The remaining log-ratio equations have exponentially small errors, and the outside mass is eventually at most~$2\epsilon$. The remaining rectangle still contains a missing cell. Otherwise at a missing cell in the deleted row the better row would outperform an inside row, contradicting terminality. The preceding argument applies for small enough~$\epsilon$. We may therefore exclude strict dominance of one pure action by another for either player.

\paragraph{Enumeration.}
The full grid gives~$K=X$. For each other possible shape of~$H$, the table counts the strict preference tables on that fixed shape which survive the preceding tests. Each three-bit word records membership in one row.
\begin{center}
\begin{tabular}{ccc|r}
 Row 1 & Row 2 & Row 3 & Surviving tables\\ \hline
 111&111&110&8\\
 111&111&100&0\\
 111&110&101&0\\
 111&110&100&0\\
 111&110&001&0\\
 111&100&100&0\\
 111&100&010&0\\
 110&101&011&2\\
 110&101&010&0
\end{tabular}
\end{center}

Here is the enumeration in detail. Take all nonempty proper subsets of the grid meeting every row and column and connected by same-row or same-column adjacency. Under row and column permutations and transposition keep the lexicographically largest row-major word in each orbit. For each of the nine representatives assign the ranks~$0,1,2$ independently in each column of~$A$ and each row of~$B$, giving~$6^6$ inputs. Discard any input with an improvement out of~$H$. From one inside cell check reachability of all the others along internal improvement edges and then along their reversals. Eight rounds of expansion suffice in each direction. Finally test~\eqref{S1} over~$H\times H^c$ and strict dominance over all ordered pairs of pure actions. The accompanying program also checks the following descriptions of both surviving patterns.

\paragraph{The six-cycle.}
Attraction in this case follows from the cycle theorem of~\cite[Theorem~4.1]{BPCycles}. We give a direct backward estimate. Number the vertices modulo six along the reversed improvement cycle. Successive steps alternate players. Let~$a_j$ be the action dropped on leaving vertex~$j$ and~$b_j>0$ the gain for that step under the negated payoffs. The~$a_j$ are the six distinct player-action pairs. At vertex~$j$, action~$a_{j-1}$ has backward growth rate~$-b_{j-1}$ and~$a_{j+2}$ has rate~$b_j$. Action~$a_{j+4}$ leads to a missing cell and has rate strictly greater than~$b_j$, while~$a_{j+3}$ also has positive rate.

Choose positive weights satisfying~$w_{j+4}b_j=w_{j+5}b_{j-1}$. The successive ratios multiply to one. If~$\pi(a)$ is the probability of action~$a$ for its player, the backward derivative of~$\sum_j w_j\log\pi(a_j)$ extends to a function affine in each player's mixture separately. At every cycle vertex it is positive by the rate comparisons. Each point of~$K$ is supported entirely on those vertices, so the derivative is uniformly positive on~$K$ and hence near it. This contradicts the upper bound of zero on the logarithmic sum along a full-support orbit.

\subsection{The game with one missing cell}

In the eight surviving tables with one missing cell the first two actions form a matching-pennies game. Against each core action of the opponent, the third action ranks between the other two. At~$(3,3)$ both players receive their worst payoffs against action~$3$. Permute the core actions and subtract the payoff of each player's third action against each opponent action. With signs reversed, the resulting payoff matrices are
\begin{equation*}\tag{S2}\label{S2}
 \begin{pmatrix}u&-v&-a\\-w&z&-b\\0&0&0\end{pmatrix},\qquad
 \begin{pmatrix}-s&t&0\\L&-M&0\\-c&-d&0\end{pmatrix}\,,
\end{equation*}
with all twelve parameters positive. Write the probabilities as~$(x_1,x_2,p)$ and~$(y_1,y_2,q)$. Now~$Z=pq$. Use backward time~$\xi$ and scores
\begin{equation*}
 F=\log(x_1/p),\quad G=\log(x_2/p),\quad
 S=\log(y_1/q),\quad T=\log(y_2/q)\,.
\end{equation*}
A prime denotes differentiation in~$\xi$. We have
\begin{equation*}\tag{S3}\label{S3}
 \begin{aligned}
 F'&=u y_1-v y_2-aq\,,& G'&=-w y_1+z y_2-bq\,,\\
 S'&=-s x_1+L x_2-cp\,,& T'&=t x_1-M x_2-dp\,.
 \end{aligned}
\end{equation*}

Use the signed determinants~$\Delta_x=uz-vw$ and~$\Delta_y=tL-sM$, taking the negative of the usual determinant for the column core. With~$p=q=0$, the unique interior mixtures equalizing the two core payoffs for each player give common backward payoffs
\begin{equation*}
 \frac{\Delta_x}{u+v+w+z}\qquad\text{and}\qquad
 \frac{\Delta_y}{s+t+L+M}\,,
\end{equation*}
respectively. If both are positive, the resulting point is a local source in the full game. If~$\Delta_x=0<\Delta_y$, keep the column mixture, so all three rows tie at zero. Give row~$3$ a small positive mass~$p$ and adjust the other row probabilities to keep the core columns tied. Their payoff difference has opposite signs at the two endpoints of the remaining mixture interval, and their common payoff stays positive by continuity. This is again a local source, with~$q=0$. The case~$\Delta_y=0<\Delta_x$ is symmetric.

Two possibilities remain. Both determinants vanish, or one is negative. In the latter case exchange players if necessary and reorder core actions to restore~\eqref{S2} with~$\Delta_x<0$. We will rule out a full-support backward orbit with~$pq\le1/4$ throughout in each case.

\subsection{When both determinants vanish}

Assume~$uz=vw$ and~$tL=sM$. Suppose such an orbit exists and put~$P(\xi)=\int_0^\xi p$ and~$Q(\xi)=\int_0^\xi q$. The critical equalities give
\begin{equation}\label{critical}
 \begin{aligned}
 G+\nu F&=J(0)-(b+\nu a)Q=:J,\qquad &&\nu=w/u\,,\\
 T+\mu S&=K_0-(d+\mu c)P,\qquad &&\mu=t/s\,,
 \end{aligned}
\end{equation}
where~$J(0)$ and~$K_0$ are the initial values on the left.

\paragraph{Both third actions have infinite total mass.}
Suppose~$Q$ is bounded. Let~$D=S-T$. Then
\begin{equation*}
 \begin{gathered}
 F'=f(D)+O(q),\qquad D'=g(F,J),\qquad
 f(D)=(u+v)\frac{e^D}{1+e^D}-v\,,\\
 g(F,J)=\frac{-(s+t)e^F+(L+M)e^{-\nu F+J}+d-c}
                 {1+e^F+e^{-\nu F+J}}\,.
 \end{gathered}
\end{equation*}
For bounded~$J$ the function
\begin{equation*}
 \int_0^D f(v_0)\,dv_0-\int_0^F g(u_0,J)\,du_0
\end{equation*}
tends uniformly to~$+\infty$ with~$|D|+|F|$. Indeed~$f$ tends to~$-v,u$ at the two ends of the line and~$g$ tends to~$L+M,-(s+t)$, respectively. The derivative~$\partial_J g$ decays exponentially at both ends, uniformly for~$J$ in a compact interval. Thus its absolute integral is uniformly bounded. Differentiating the displayed function cancels the two terms~$fg$, leaving~$O(q)$ since~$J'=O(q)$. The assumed integrability bounds~$D,F$, and hence~$G$. Therefore~$p$ is bounded below and~$P\to\infty$. By~\eqref{critical} and boundedness of~$S-T$, both~$S,T\to-\infty$, so~$q\to1$, a contradiction. Exchanging players and reordering the core proves that~$P$ is unbounded as well.

\paragraph{Cancellation of the core payoffs.}
Choose positive~$\lambda_i,\mu_i$ so that
\begin{equation*}
 \lambda_1 u=\mu_1s,\qquad\lambda_1 v=\mu_2t,\qquad
 \lambda_2 w=\mu_1L,\qquad\lambda_2 z=\mu_2 M\,.
\end{equation*}
The two determinant equalities ensure compatibility. Let~$x_1(f,J),x_2(f,J)$ be the first two probabilities obtained by normalizing~$(e^f,e^{-\nu f+J},1)$. Define
\begin{equation*}
 R(F,J)=\int_0^F\big(\lambda_1 x_1(f,J)-\nu\lambda_2 x_2(f,J)\big)\,df\,.
\end{equation*}
This function is bounded below for~$J\le J(0)$. On the positive half-line the negative part of the integrand is at most~$\nu\lambda_2e^{-\nu f+J(0)}$, and on the negative half-line the positive part is at most~$\lambda_1e^f$.

Direct differentiation gives
\begin{equation*}
 \partial_F\big(\partial_J R-\lambda_2 x_2\big)
       =(\lambda_2-\lambda_1)x_1x_2\,.
\end{equation*}
At~$F=0$ the expression in parentheses tends to zero as~$J\to-\infty$. The product~$x_1x_2$ tends pointwise to zero and is dominated by~$e^{-f\nu+J(0)}$ for~$f\ge0$ and by~$e^f$ for~$f\le0$. Dominated convergence thus gives~$\partial_J R-\lambda_2x_2=o(1)$ uniformly in~$F$. Since~$Q\to\infty$, along the orbit
\begin{equation*}
 R'=\lambda_1x_1 F'+\lambda_2 x_2G'+o(1)q\,.
\end{equation*}
Construct the analogous function for~$S,T$ with weights~$\mu_1,\mu_2$ using the second equation of~\eqref{critical}. On adding the derivatives, all core terms cancel by~\eqref{S3}, leaving
\begin{equation*}
 -(\lambda_1a x_1+\lambda_2b x_2)q
 -(\mu_1c y_1+\mu_2d y_2)p+o(1)(p+q)\,.
\end{equation*}
Since~$pq\le1/4$, we have~$4pq\le2\sqrt{pq}\le p+q$. Thus~$(1-p)q+(1-q)p\ge(p+q)/2$. Eventually the derivative is bounded above by a negative constant times~$p+q$. Its integral tends to~$-\infty$, contradicting the two lower bounds.

\section{A negative determinant and a planar return map}\label{gap}

Assume now that
\begin{equation*}
 r=u/v,\qquad \ell=z/w,\qquad r\ell<1\,.
\end{equation*}
Strictness gives~$c\ne d$. Simultaneously interchanging the two core rows and the two core columns preserves~$r\ell<1$ and allows us to take~$k=d-c>0$. We impose no sign restriction on~$tL-sM$.

Suppose a full-support backward orbit satisfies~$pq\le1/4$ at all times. We first pass to a limit in which actions are used only while their scores are maximal. We then follow this motion from one upward crossing of~$F=0$ to the next. The normalized crossing data would give an orbit with compact closure for a fixed-point-free orientation-preserving homeomorphism of the plane.

\subsection{Rescaling the scores}

Take~$n_j\to\infty$ and replace each score~$F(\xi)$ by~$F(n_j\xi)/n_j$, and likewise for~$G,S,T$. Bounded derivatives give a locally uniformly convergent subsequence. For the probabilities evaluated at~$n_j\xi$, take a further subsequence converging weakly star in~$L^\infty$ on each bounded time interval, using a diagonal argument. Keep the same notation for the limits. The scores are Lipschitz, start at zero and satisfy the integral form of~\eqref{S3}. The limiting probabilities are nonnegative and sum to one for each player almost everywhere.

Almost everywhere only maximizers of~$(F,G,0)$ and~$(S,T,0)$ can carry positive mass. Wherever an action has a strict score deficit, its original probability tends locally uniformly to zero. Moreover, there is no time with~$F,G,S,T$ all negative. At such a time both original third-action probabilities would tend to~$1$, contradicting~$pq\le1/4$. This last argument uses a strict score gap and requires no convergence of products of weak limits.

Choose~$\nu\in(u/w,v/z)$. All three coefficients~$u-\nu w,-v+\nu z,-a-\nu b$ are strictly negative, so for some~$\delta_0>0$,
\begin{equation*}\tag{S4}\label{S4}
 F+\nu G\le-\delta_0\xi\qquad(\xi>0)\,.
\end{equation*}
Thus at most one core row score is nonnegative at a positive time. On any interval where~$F,G<0$ we have~$p=1$ almost everywhere and~$\max(S,T)>0$ throughout its interior. Otherwise both column scores would immediately become negative since~$S'=-c$ and~$T'=-d$.

\begin{lemma}\label{sm:return}
There exists~$C_0>1$ such that every interval~$[u_0,C_0u_0]$ with~$u_0>0$ contains a time with~$G>0$.
\end{lemma}
\begin{proof}
In fact the positive-time level set~$G=0$ has measure zero. There~$F<0$ by~\eqref{S4}, so~$x_1=0$ almost everywhere. An absolutely continuous function has derivative zero almost everywhere on each level set. Hence~$G'=0$ almost everywhere on this set. By~\eqref{S3} we must have~$0<y_2<1$, which requires~$T=S$ or~$T=0$. But there
\begin{equation*}
 T'\le-\min(M,d),\qquad (S-T)'=(L+M)x_2+kp\ge\min(L+M,k)>0\,.
\end{equation*}
Applying the same level-set fact to~$T$ and~$S-T$ proves the assertion.

Consequently~$x_2=0$ almost everywhere on an interval where~$G\le0$. First~$S'\le-\min(s,c)$, then once~$S<0$ we have~$F'\le-\min(v,a)$, and once~$F<0$ also, $T'=-d$ almost everywhere. Each score is bounded in absolute value by a constant times the time, since the initial values vanish and the speeds are bounded. Starting at~$u_0$, these successive decreases therefore make~$S,F,T$ strictly negative within a fixed multiple of~$u_0$ if~$G\le0$ persists. Then~$q=1$ and~$G'=-b$ almost everywhere, forcing~$G<0$ as well. Taking~$C_0$ large enough gives the contradiction.
\end{proof}

\paragraph{The first crossing.}
On a component of~$\{G>0\}$ we have~$x_2=1$, $T'=-M$ and~$S'=L$. The component must end in finite time, since eventually~$S$ would be uniquely maximal and~$G'=-w$. At its right endpoint we must have~$S>\max(T,0)$. Indeed, if~$T\ge\max(S,0)$ there, then just to the left~$T$ is uniquely maximal and~$G'=z>0$, preventing exit. This also excludes~$T=0\ge S$. If~$T<0$ and~$S\le0$, then~$F<0$ near the endpoint and~$G'\le-\min(w,b)$ there. Immediately after exit~$p=1$ and both column scores become negative, which is impossible.

After exit~$p=y_1=1$ until the next change. Thus~$F'=u$, $G'=-w$ and~$(S-T)'=k>0$. The score~$S$ cannot fall to zero before~$F$ reaches zero, since both row scores would still be negative. Nor can the two hits coincide. In that case~$T,G<0$ nearby, so~$S'\le-\min(s,c)$ and then~$q=1$ forces~$F'=-a$. All four scores would become negative. We have reached the section
\begin{equation*}\tag{S5}\label{S5}
 F=0,\qquad G=-wh<0,\qquad D=S-T>0,\qquad S>0\,.
\end{equation*}

\subsection{Times between successive crossings}

In the return calculation the capital letters~$A,B,C,I,N,O$ denote durations. Put
\begin{equation*}
 \sigma=\frac{s}{s+t},\qquad\tau=\frac M{M+L},\qquad
 \omega=\frac{st}{s+t},\qquad\widetilde\omega=\frac{ML}{M+L},\qquad
 W=\sigma D-S\,.
\end{equation*}
We write~$a_+=\max(a,0)$ for the positive part of any real number~$a$. All statements about the actions used over a time interval hold almost everywhere.

\paragraph{The first row.}
After~\eqref{S5}, $F$ becomes positive and~$x_1=1$. As~$S'=-s$ and~$T'=t$, the column player uses~$y_1,q,y_2$ in order for times~$A,B,C$, allowing~$B=0$. The score~$F$ increases during the first interval and decreases thereafter until it reaches zero. This cannot happen during the middle interval or at its right endpoint. There~$S,G<0$, so~$F'\le-\min(a,v)$ forces~$p=1$ immediately afterwards, driving both column scores below zero. Thus~$A,C>0$.

The common column score at the intersection of the two lines is~$S-\sigma D=-W$. Let~$U$ be its positive part. Integrating the constant speeds and using~$uA-aB-vC=0$ gives
\begin{equation*}\tag{S6}\label{S6}
 \begin{gathered}
 B=W_+/\omega,\quad U=(-W)_+,\quad
 A=(D-tB)/(s+t),\quad C=rA-(a/v)B\,,\\
 (S,T)_{\rm in}=(U+sA,U-t(A+B))\,,\\
 (S,T)_{\rm out}=(U-s(B+C),U+tC),\qquad E=(s+t)C+sB\,.
 \end{gathered}
\end{equation*}
At exit~$F=0$, $G<0$ and~$T-S=E>0$. Initially~$p=y_2=1$. Continue this segment linearly up to~$G=0$, whether or not the column player switches earlier. The time required and the value of~$T-S$ there are
\begin{equation*}\tag{S7}\label{S7}
 J=\frac{h+A+(b/w)B-\ell C}{\ell}\ge h/\ell,\qquad D_2=E-kJ\,.
\end{equation*}
The inequality follows from~$C\le rA$ and~$r\ell<1$. Define
\begin{equation*}
 S_2=U-s(B+C)-cJ,\quad T_2=U+tC-dJ,\quad W_2=\tau D_2-T_2\,.
\end{equation*}
If~$D_2<0$, these are extrapolated values. Write~$h^+,D^+,S^+,T^+,W^+$ for data at the next visit to~\eqref{S5}.

\paragraph{The score~$G$ reaches zero, $D_2\ge0$.}
The segment lasts for time~$J$. While both core row scores are negative, the larger column score must remain positive. It is still positive at the endpoint. Indeed, if~$G=0$ and~$T_2=0\ge S_2$, then~$F<0$ nearby, so~$T'\le-\min(M,d)$. Immediately to the right~$T<0$ and~$G'\le-\min(w,b)$, forcing~$p=1$ and~$S'=-c$. Again all four scores would be negative.

If~$D_2>0$, then~$y_2=1$ throughout a neighborhood of entry. Thus~$G'=z>0$ there and the second row becomes active. With~$x_2=1$, the column player uses~$y_2,q,y_1$ for times~$I,N,O$. As for the first row, $G$ cannot return to zero while~$q=1$ or just as this interval ends. Otherwise~$F,T<0$ and~$G'\le-\min(w,b)$ would force~$p=1$ with both column scores falling below zero. Hence~$I,O>0$.

If~$D_2=0$, we have~$S_2=T_2>0$ and~$F<0$. Near the hit, $(S-T)'\ge\min(k,L+M)>0$. Thus~$y_1=1$ immediately afterwards and~$G$ touches zero without becoming positive. Set~$I=N=O=0$. Both cases give
\begin{equation*}\tag{S8}\label{S8}
 \begin{gathered}
 N=(W_2)_+/\widetilde\omega,\quad V=(-W_2)_+,\quad
 I=(D_2-LN)/(M+L),\quad O=\ell I-(b/w)N\,,\\
 (S_2,T_2)=(V-L(I+N),V+MI),\qquad E_2=(M+L)O+MN\,.
 \end{gathered}
\end{equation*}
The final segment has~$p=y_1=1$ until~$F=0$, as in the construction of~\eqref{S5}. Its duration equals~$h^+$, since it starts at~$G=0$ and~$G'=-w$. Integrating gives
\begin{equation*}\tag{S9}\label{S9}
 \begin{gathered}
 h^+=\frac{J+I+(a/v)N-rO}{r}\ge J/r,\qquad D^+=E_2+kh^+\,,\\
 S^+=V+LO-ch^+,\qquad T^+=V-M(N+O)-dh^+\,.
 \end{gathered}
\end{equation*}

\paragraph{The columns switch first, $D_2<0$.}
Put~$\Delta=-D_2/k$. Then~$0<\Delta<J$, and the segment with~$p=y_2=1$ lasts just~$J-\Delta=E/k$. The two column scores meet at a positive value while~$G<0$. The segment with~$p=y_1=1$ then lasts~$h_0=(J-\Delta)/r$ until~$F=0$. At the switch~$G=-z\Delta$, so the return data are
\begin{equation*}\tag{S10}\label{S10}
 \begin{aligned}
 h^+&=h_0+\ell\Delta,& D^+&=kh_0=E/r\,,\\
 S^+&=S_2+c\Delta-ch_0,& T^+&=T_2+d\Delta-dh_0\,.
 \end{aligned}
\end{equation*}
In both cases~$S^+>0$ by the same simultaneous-hit argument used to reach~\eqref{S5}. The strict crossings and the single contact case above determine the required itinerary. We have used no uniqueness assertion for the limiting equations at arbitrary ties.

\begin{lemma}\label{sm:compact}
Successive crossings give an infinite sequence~$(D/h,W/h)$ contained in a compact subset of the open right half-plane.
\end{lemma}
\begin{proof}
At a crossing time~$\xi$ we have~$c_1\xi\le h\le c_2\xi$ for positive constants by~\eqref{S4} and bounded speeds. Thus both ratios are bounded. If~$D_2\ge0$ a return takes at least~$h/\ell$ time. If~$D_2<0$, then~$B=0$. Otherwise~\eqref{S6} gives~$S=-s(B+C)<0$ at the first exit, and~$S$ then decreases up to the column switch, where it must be positive. With~$B=0$ we have~$E=rD$, so~$D^+=D$. Each such return takes at least~$rD/k$ time. Thus returns cannot accumulate at a finite time, whether there are infinitely many returns of the first kind or eventually only returns of the second kind.

Finally~$E\le c_3D$ for some constant by~\eqref{S6}, while~$J\ge h/\ell$. If~$D/h$ is sufficiently small, then~$D_2<0$. In this case
\begin{equation}\label{scaleinc}
 h^+-\ell J=(1/r-\ell)(J-\Delta)>0\,,
\end{equation}
so~$h^+>h$ and~$D^+=D$. All subsequent returns would be of the second kind, with no visit to~$G>0$. This contradicts Lemma~\ref{sm:return}. Hence~$D/h$ is bounded away from zero.
\end{proof}

\subsection{Extension to a homeomorphism of the half-plane}

Ruling out a periodic itinerary would leave open the possibility of a nonperiodic orbit with compact closure. To exclude it, we extend the normalized return to an orientation-preserving homeomorphism of the whole right half-plane and rule out fixed points even in the added region.

Use homogeneous coordinates~$(D,W,h)$, where~$D,h>0$ and~$W\in\R$, representing~$(D/h,W/h)$. At the intermediate stage use~$(D_2/J,W_2/J)$. Write~$m_0\ge1$ for a factor to be chosen below and~$C_*>0$ for a common truncation constant.

\paragraph{First half of the return.}
Replace~$B$ in~\eqref{S6} by
\begin{equation*}
 B=\min\{W_+/\omega,\gamma D\},\qquad
 \gamma=\frac{r}{rt+(s+t)a/v}\,.
\end{equation*}
Keep the formulas for~$A,C,E$. The truncation imposes exactly~$C\ge0$, and we have~$A>0$ and~$E>0$. Set
\begin{equation*}
 U=\omega B-W,\qquad
 \widehat U=\begin{cases}U& U\ge0\,,\\m_0 U& U<0\,,\end{cases}
 \qquad \widehat W=\omega B-\widehat U\,.
\end{equation*}
The input scores remain~$(S,T)=(U+sA,U-t(A+B))$. At exit replace~$U$ by~$\widehat U$. Set
\begin{equation*}\tag{S11}\label{S11}
 J=h/\ell+\min\{C_* h,\ (A+(b/w)B-\ell C)/\ell\}\,.
\end{equation*}
The second term is nonnegative since~$C\le rA$. The intermediate coordinates are given by
\begin{equation*}
 D_2=E-kJ,\qquad T_2=\widehat U+tC-dJ,\qquad W_2=\tau D_2-T_2\,.
\end{equation*}

We verify in three steps that the normalized map is an orientation-preserving homeomorphism onto~$D_2/J>-k$.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The map~$(D,W)\mapsto(E,\widehat W)$ is a positively homogeneous homeomorphism of the right half-plane. For~$W\le\omega\gamma D$ we have~$\widehat W=W$ and
\begin{equation*}
 E=rD+\big(s-rt-(s+t)a/v\big)W_+/\omega\,.
\end{equation*}
Above the dividing ray we have~$C=0$, $E=s\gamma D$ and~$\widehat W=m_0 W-(m_0-1)\omega\gamma D$. The linear pieces have positive determinant and agree on their boundaries. In particular the positive dividing ray maps to~$\widehat W=(\omega/s)E$, with the two regions mapping onto opposite sides.
\item Replace the denominator~$h$ by~$J$. Along each ray the radius changes by
\begin{equation*}
 x\longmapsto \frac{x}{1/\ell+\min(C_*,\lambda x)}\,,
\end{equation*}
where~$\lambda\ge0$ depends continuously on direction by homogeneity and the first step. This function is strictly increasing and unbounded. Its inverse varies continuously with direction, since the denominators are uniformly bounded above and away from zero. This gives an orientation-preserving homeomorphism.
\item Since~$tC=tE/(s+t)-\omega B$, we have
\begin{equation*}
 D_2=E-kJ,\qquad W_2=\widehat W+(\tau+\sigma-1)E+(d-\tau k)J\,.
\end{equation*}
After division by~$J$ this is a shear and a translation.
\end{enumerate}

\paragraph{Second half of the return.}
For~$D_2\ge0$ take
\begin{equation*}
 N=\min\left\{\frac{(W_2)_+}{\widetilde\omega},
 \frac{\ell D_2}{\ell L+(M+L)b/w}\right\},\qquad
 V=\widetilde\omega N-W_2\,.
\end{equation*}
This imposes~$O\ge0$ in~\eqref{S8}. Define~$\widehat V$ as~$V$ for~$V\ge0$ and~$m_0 V$ otherwise. Keep~$I,O,E_2$ from~\eqref{S8}, put~$\widehat W_2=\widetilde\omega N-\widehat V$ and take
\begin{equation*}
 h^+=J/r+\min\{C_*J,\ (I+(a/v)N-rO)/r\}\,.
\end{equation*}
Use~\eqref{S9} with~$\widehat V$ in place of~$V$ in the output scores. The final shear now reads
\begin{equation*}
 D^+=E_2+kh^+,\qquad W^+=\widehat W_2+(\sigma+\tau-1)E_2+(c+\sigma k)h^+\,.
\end{equation*}
The same three steps, with~$(M,L,\ell,b/w)$ replacing~$(s,t,r,a/v)$ in the first step and~$r$ replacing~$\ell$ in the second, give an orientation-preserving homeomorphism from~$D_2/J>0$ onto~$D^+/h^+>k$.

On~$-kJ<D_2<0$ use~$h^+,D^+$ from~\eqref{S10}. Subtract from both output scores~$S^+,T^+$ in that formula the quantity
\begin{equation*}
 (m_0-1)\big(W_2+(d-\tau k)D_2/k\big)_+\,.
\end{equation*}
The argument of the positive part is~$-(T_2+d\Delta)$, the negative of the common score at the column switch. Thus the correction vanishes on actual returns. The first normalized coordinate
\begin{equation*}
 \frac{D^+}{h^+}=\frac{k(J-\Delta)}{J-\Delta+r\ell\Delta}
\end{equation*}
increases strictly from~$0$ to~$k$ as~$D_2/J$ increases from~$-k$ to zero. For fixed~$D_2/J$, the coordinate~$W^+/h^+=(\sigma D^+-S^+)/h^+$ is a continuous piecewise affine function of~$W_2/J$ with slopes~$J/h^+$ and~$m_0J/h^+$. It is a strictly increasing surjection.

At~$D_2=0$ both sides give~$h^+=J/r$, $D^+/h^+=k$ and
\begin{equation*}
 \frac{W^+}{h^+}=c+\sigma k+\frac rJ\big(W_2+(m_0-1)(W_2)_+\big)\,.
\end{equation*}
They thus agree on the common boundary and map it bijectively onto the separating line. The combined map is continuous, one-to-one and onto the right half-plane. It is a homeomorphism by invariance of domain and preserves orientation on the two open pieces, hence everywhere.

\paragraph{Choice of constants.}
For actual returns~$A+B=O(D)$, $J\ge h/\ell$, and on the second-row branch~$I+N=O(D_2)$ with~$0\le D_2\le E=O(D)$. Lemma~\ref{sm:compact} therefore lets us choose~$C_*$ once so neither time truncation changes any actual return. The nonnegativity constraints on~$C,O$ already hold there, and the unmodified~$U,V$ are nonnegative wherever used. Thus the extended map agrees with the whole sequence, independently of~$m_0$.

Denote the resulting self-homeomorphism by~$\mathcal T$. Everywhere on its domain the scale ratio~$\Lambda=h^+/h$ satisfies
\begin{equation*}
 \Lambda\le(1/\ell+C_*)(1/r+C_*)\,,
\end{equation*}
since also on the branch~$D_2<0$ we have~$h^+\le J/r$. Fix~$m_0$ strictly larger than this bound and~$1$.

\subsection{Exclusion of fixed points}

At a fixed point of~$\mathcal T$ we would have~$D^+=\Lambda D$, $S^+=\Lambda S$ and~$T^+=\Lambda T$. These equalities follow from the normalized coordinates since~$S=\sigma D-W$ and~$T=S-D$.

Suppose first that~$D_2<0$. Then~\eqref{scaleinc} gives~$h^+>\ell J\ge h$. If~$B=0$, then~$E=rD$ and~$D^+=D$, contradicting~$\Lambda>1$. If~$B>0$, then~$U\le0$. The corrected version of~\eqref{S10} gives
\begin{equation*}
 S^+\le\widehat U-s(B+C)-c(J-\Delta+h_0)
       <m_0U\le\Lambda U<\Lambda(U+sA)\,,
\end{equation*}
also impossible.

Now~$D_2\ge0$ and~$\Lambda\ge1/(r\ell)>1$. If~$U<0$, then the first truncation forces~$C=0$, so~$T_2=m_0U-dJ<0$. The input identity~$T_2=V+MI$ implies~$V<0$, which forces~$O=0$. Thus~$S^+=m_0 V-ch^+<m_0^2 U<\Lambda(U+sA)$. If~$U\ge0$ but~$V<0$, we again have~$O=0$ and hence~$S^+<0$ despite~$S>0$.

It follows that~$U,V\ge0$. Both score modifications are inactive. Matching the two pairs of input and output scores gives
\begin{equation*}\tag{S12}\label{S12}
 \begin{aligned}
 V-L(I+N)&=U-s(B+C)-cJ\,,\\
 V+MI&=U+tC-dJ\,,\\
 \Lambda(U+sA)&=V+LO-ch^+\,,\\
 \Lambda(U-t(A+B))&=V-M(N+O)-dh^+\,.
 \end{aligned}
\end{equation*}
Put~$\eta=J/h^+$. From~$J\ge h/\ell$ and~$h^+\ge J/r$ we obtain
\begin{equation*}
 \eta\le r,\quad\eta\Lambda\ge1/\ell>r,\quad
 C\le rA<\eta\Lambda A,\quad \eta O\le\eta\ell I\le I\,.
\end{equation*}
Eliminate~$c$ from the first and third equations of~\eqref{S12} and~$d$ from the second and fourth. The resulting inequalities are
\begin{equation*}\tag{S13}\label{S13}
 \begin{aligned}
 LN&<sB+(1+\eta)V-(1+\eta\Lambda)U\,,\\
 \eta\Lambda tB&<\eta MN+(1+\eta\Lambda)U-(1+\eta)V\,.
 \end{aligned}
\end{equation*}
Indeed, equality holds after adding to the respective right sides the strictly negative terms
\begin{equation*}
 s(C-\eta\Lambda A)+L(\eta O-I),\qquad
 t(C-\eta\Lambda A)+M(\eta O-I)\,.
\end{equation*}
This includes the contact case~$D_2=0$.

If~$B=N=0$, addition gives a contradiction. If~$B>0=N$, then~$U=0$ contradicts the second inequality. If~$N>0=B$, then~$V=0$ contradicts the first. Finally, if~$B,N>0$, we have~$U=V=0$. By~\eqref{S12} and~$c,d>0$,
\begin{equation*}
 LO>\Lambda sA,\qquad tC>MI\,.
\end{equation*}
Thus~$tLCO>\Lambda sMAI$, whereas~$CO\le r\ell AI<AI$, giving~$tL>\Lambda sM$. Multiplying the two inequalities in~\eqref{S13} gives~$\Lambda tL<sM$, impossible since~$\Lambda>1$.

The right half-plane is homeomorphic to the plane. By Brouwer's plane translation theorem~\cite[Theorem~1.8]{Bonino}, every point of a fixed-point-free orientation-preserving plane homeomorphism has an invariant open neighborhood on which the map is conjugate to a nonzero translation. In particular, there are no nonwandering points. Yet the forward orbit in Lemma~\ref{sm:compact} has an accumulation point inside the half-plane. Every neighborhood of that point is visited at two distinct iterates and hence meets a positive iterate of itself. This contradiction rules out the proposed backward orbit and completes the proof of Theorem~\ref{sm:main}.

\section{The sign test and its scope}\label{scope}

\begin{corollary}\label{sm:criterion}
In a strict~$3\times3$ game, first test~\eqref{S1}. If it holds for any indicated pair of cells, then~$K$ does not attract. Otherwise~$K$ attracts unless~$H$ misses exactly one cell and neither player has a pure action strictly dominating another. In this remaining case arrange the reversed payoffs as in~\eqref{S2}. Then
\begin{equation}\label{sign}
 K\text{ fails to attract}\quad\Longleftrightarrow\quad
 \Delta_x\ge0,\quad\Delta_y\ge0,\quad\Delta_x+\Delta_y>0\,,
\end{equation}
where~$\Delta_x=uz-vw$ and~$\Delta_y=tL-sM$.
\end{corollary}
\begin{proof}
The small-support, dominance and cycle arguments in Section~\ref{sm:section} use only the absence of~\eqref{S1}. In the remaining pattern the right side of~\eqref{sign} gives a local source. When both determinants vanish, the cancellation argument excludes backward orbits near~$K$ outside it. When either determinant is negative, Section~\ref{gap} excludes them. Neither exclusion requires any further test for a local source.
\end{proof}

\begin{example}\label{criticalexample}
For~$\zeta>0$ take the \emph{negated} payoffs
\begin{equation*}
 \begin{pmatrix}
 \zeta&-1&-1\\-1&1&-2\\0&0&0
 \end{pmatrix},\qquad
 \begin{pmatrix}
 -1&\zeta&0\\1&-1&0\\-1&-2&0
 \end{pmatrix}\,.
\end{equation*}
In the original game the four core cells form an improvement cycle. Each of the other four cells apart from~$(3,3)$ can be inserted into the cycle on the edge in its row or column. Thus all eight cells form a sink. The rankings are strict and independent of~$\zeta$. No pair satisfies~\eqref{S1}, and neither player has a pure action strictly dominating another pure action. Since~$\Delta_x=\Delta_y=\zeta-1$, we have
\begin{equation*}
 K\text{ is a minimal attractor}\quad\Longleftrightarrow\quad 0<\zeta\le1\,.
\end{equation*}
In Proposition~\ref{two:five} the graph determines that the content needs to be enlarged, but the enlargement depends on payoffs. Within this three-by-three family the preference graph alone leaves open whether any enlargement is needed.
\end{example}

\paragraph{What the tests decide.}
For rational input the comparisons in~\eqref{T3}, \eqref{S1} and~\eqref{sign} are exact. If the sink is unspecified, one first finds the terminal strongly connected components of the finite preference graph. In the two-row completion formula~\eqref{T8}, support invariance settles the first two exclusions in~\eqref{T7}. Only the two endpoint regions require following the past of a point. The formula gives no finite-time membership test for arbitrary real initial data. The three-by-three result assumes strict preferences and leaves the completion problem open when the content fails to attract.

\paragraph{Finite verification.}
The accompanying program~\texttt{anc/exact\_checks.py} uses only the Python standard library. It generates the nine representatives, checks~$9\cdot6^6=419\,904$ combinations of a representative and a preference table, and verifies the cycle and matching-pennies patterns. It also checks the graphs and payoff identities in Proposition~\ref{two:five} at~$v=3/2,2,5/2$ and in Example~\ref{criticalexample} at~$\zeta=1/2,1,2$ using rational arithmetic. The arguments for the flow and the full parameter intervals are analytic.

\end{document}